\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype,xurl}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={3D Navier-Stokes Breaks Every Continuous Forecast Below Its Critical Threshold, Even With Noise},
  pdfauthor={Dave Goel}
}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\PP}{\mathbb P_{\sigma}}
\DeclareMathOperator{\diver}{div}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[No Continuous Forecast for 3D Navier--Stokes Below Criticality]{3D Navier--Stokes Breaks Every Continuous Forecast Below Its Critical Threshold, Even With Noise}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25487978}{December 21, 2026, 12:33 UTC}\footnotemark[1]\;\textperiodcentered\;\href{https://mathpreprints.org/IPCLX.DNGRS}{mathpreprints.org/IPCLX.DNGRS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that every selection of global suitable Leray--Hopf solution laws for the three-dimensional incompressible Navier--Stokes equations is discontinuous at a prevalent set of initial velocities, on both Euclidean space and the torus. This holds for every globally Lipschitz Hilbert--Schmidt diffusion on the energy space, including zero noise and arbitrary additive trace-class noise, with no other force. At each of these data, two sequences of smooth approximations force incompatible one-time laws at every sufficiently small fixed positive time. At the limiting datum a continuum of global laws are mutually singular on every initial interval. The result holds in each initial Sobolev topology of order zero to strictly below one half. Even with only an expected energy inequality at bounded stopping times, or in Romito's heat-subtracted additive class, every selection is discontinuous on a dense set; the critical endpoint of order one half and uniqueness from smooth initial velocities remain open. The proof deforms the vortex train of Buckmaster, Coiculescu and Li to obtain arbitrarily small positive maximal growth exponents and uses a centered energy estimate to control arbitrary rough exterior data.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/IPCLX.DNGRS}{mathpreprints.org/IPCLX.DNGRS} and \href{https://github.com/david44hello/paper_3d-navier-stokes-no-feller-selection/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-21, 12:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25487978}{doi:10.5281/zenodo.25487978} (latest \href{https://doi.org/10.5281/zenodo.25487977}{25487977}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-navier-stokes-no-feller-selection/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 02:16 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25565879}{doi:10.5281/zenodo.25565879} $\cdot$ \href{https://github.com/david44hello/paper_3d-navier-stokes-no-feller-selection/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_3d-navier-stokes-no-feller-selection/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-24-000022&version=1}). 1 of 4 checked statements is proved unconditionally (the existence of global suitable laws for every initial velocity, in Proposition~\ref{prop:laws}), and 3 (Theorem~\ref{thm:main} (i) and~(ii) with the absence of a Feller selection, its last assertion for stopped-energy solutions, and its last assertion for Romito's class) are proved from explicit results of Buckmaster, Coiculescu and Li~\cite{BCL} (Sections~3, 5--7 and~18, some of them in a form that follows from the proofs there) and two textbook facts (the Calder\'on--Zygmund inequality and the recovery of the pressure) passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Lemma~\ref{lem:noise}, the pressure and the convergence for all~$s$ at once in Proposition~\ref{prop:cut}, the joint realization in Proposition~\ref{prop:laws}, Proposition~\ref{prop:center}, the inclusion of the supermartingale formulation of Flandoli and Romito~\cite{FRstop} in class~(b), the remark on zero noise after Theorem~\ref{thm:main}, and the comparison with~\cite{Romito} above order~$1/2$ are not formalized in Lean as stated. The Lean proof for Romito's class goes through class~(b), where the paper argues directly.}

\section{Results}
For a fluid with more than one possible evolution, can one choose a law of motion continuously in the initial velocity? Even allowing randomization of this choice, we give a negative answer. The discontinuity can be detected at a single time by observing just one spatial average of the velocity.

\subsection{Setting}
Let $D=\R^3$ or $\T^3=\R^3/\mathbb Z^3$. Write $H$ for solenoidal $L^2(D)$, allowing either the mean-zero or unrestricted convention on the torus, $H^s_\sigma=H^s(D)\cap H$, and $\PP$ for orthogonal projection onto $H$. Consider
\begin{equation}\label{eq:main}
 du=(\Delta u-\diver(u\otimes u)-\nabla p_u)\,dt+G(u)\,dW,\qquad
 u(0)=h\in H,\qquad \diver u=0 .
\end{equation}
Here $W$ is cylindrical Brownian motion on a separable real Hilbert space $K$ and $G:H\to L_2(K,H)$ is any globally Lipschitz map to the Hilbert--Schmidt operators. In particular, zero noise and any additive noise with covariance of finite trace are allowed, including injective covariance of arbitrary trace; transport noise involving unbounded spatial differentiation lies outside this class. There is no additional body force. Fixing unit viscosity and torus period is just normalization by constant space, time and velocity changes with Brownian scaling. Divergence contracts the second index, and $p_u=\mathcal R(u\otimes u)$ with $\mathcal R(F)=\sum_{ij}R_iR_jF_{ij}$ for the Riesz transforms (zero mode removed).

We work with martingale solutions: on some filtered probability space, $u$ is progressive, weakly continuous in $H$, locally in time in $L^2_t H^1_x$ down to zero, and satisfies \eqref{eq:main} on smooth compact spatial tests, with $W$ Brownian in the given filtration. Solenoidal tests suffice by the pressure formula. Write $e=|u|^2/2$, $G_k=G(u)e_k$ in an orthonormal basis of $K$. We distinguish three solution classes according to their energy control:
\begin{enumerate}[label=(\alph*)]
\item \emph{Suitable Leray--Hopf martingale solutions}, satisfying both the global It\^o energy inequality ($\chi=1$) and the local It\^o energy inequality for every nonnegative smooth compactly supported spatial weight $\chi$:
\begin{align}
 \int_D\chi e(t)+\int_s^t\!\int_D\chi|\nabla u|^2
 &\le\int_D\chi e(s)+\int_s^t\!\int_D
 \Big[e\Delta\chi+(e+p_u)u\cdot\nabla\chi+
 \tfrac12\chi\sum_k|G_k|^2\Big]\,dr \nonumber\\
 &\quad+\sum_k\int_s^t\left(\int_D\chi u\cdot G_k\right)dW^k_r ,
 \label{eq:energy}
\end{align}
almost surely from $s=0$ and almost every $s>0$, for all later $t$ (in particular, attainment at zero is strong).
\item \emph{Stopped-energy martingale solutions}, satisfying only the weak equation, energy-class paths and the expected global energy inequality from zero at every bounded stopping time \eqref{eq:stopEnergy} (which includes the supermartingale formulation of Flandoli and Romito \cite{FRstop}).
\item \emph{Heat-subtracted additive solutions} on the mean-zero torus in the sense of Romito \cite[Definition 2.2]{Romito}, governed by the global energy inequality after subtracting the stochastic heat convolution (compared explicitly at the end of Section~\ref{sec:assembly}).
\end{enumerate}
Existence and closure for class~(a) are included below. A law refers to the velocity alone, with the sigma field of the time evaluations (equivalently of the countable dense scalar observations at rational times, adjoining endpoints). A selection chooses one law for each datum. The Feller property here requires continuity of the mean of each bounded continuous function on $H$ at each positive time. We do not require the selection to be Markov in the negative results.

A Borel subset of a separable Banach space is prevalent if some compactly supported probability gives every translate of its complement measure zero \cite{HSY}. This is a translation-based notion and does not assert probability one under arbitrary preassigned distributions or Baire genericity.

\begin{theorem}\label{thm:main}
For each $0\le s<1/2$ there is a prevalent set in $H^s_\sigma$, independent of $G$, with the following properties for every $G$ as above.
\begin{enumerate}[label=(\roman*)]
\item From each $h$ in this set there is a continuum of global suitable solution laws pairwise mutually singular even when restricted to any initial interval of positive length.
\item There are two sequences of smooth data converging to $h$ in $H^s_\sigma$. For each sufficiently small fixed $t>0$ some bounded continuous function of one linear observation in $H$ has expectations at time $t$ separated by at least $1/2$ on the two sequences, for all sufficiently late indices and \emph{every} choice of global suitable laws. In particular no such selection is Feller, even with the stronger initial topology.
\end{enumerate}
For each $0\le s<1/2$, the discontinuity assertion in~\textup{(ii)} holds on a dense set in $H^s_\sigma$ even if one requires only the weak equation, energy-class paths and the expected energy inequality from zero at bounded stopping times \eqref{eq:stopEnergy}, and likewise on a dense set for Romito's heat-subtracted additive class \cite[Definition 2.2]{Romito} on the mean-zero torus.
\end{theorem}

The result concerns rough limiting data below the scaling-critical Sobolev index $s=1/2$; it makes no assertion at the endpoint $s=1/2$ and does not decide uniqueness from smooth initial velocities. The small-time threshold may depend on the datum and diffusion, and the observing functional may depend on time. At zero noise the construction in~(i) also gives distinct deterministic suitable solutions by taking sample paths.

\subsection{Prior results and the difficulty with causality}
Flandoli and Romito \cite{FRstop} obtain Markov selections on the torus and strong Feller continuity in a more regular topology under nondegeneracy assumptions. Romito \cite[Theorem 4.1]{Romito} reaches every Sobolev order strictly above $1/2$ under his Assumption 2.4. We compare the solution classes explicitly at the end of Section~\ref{sec:assembly}. We make no assertion at the endpoint $s=1/2$.
The nonuniqueness of Markov selections of Hofmanov\'a, Zhu and Zhu \cite{HZZ} uses a relaxed energy condition. In the Leray class, the constructions with additive noise of Bru\'e, Jin, Li and Zhang \cite{BJLZ} and with multiplicative noise of Hofmanov\'a, Zhu and Zhu \cite{mult} involve an additional body force.

Our two starting points are the unforced vortex train of Buckmaster, Coiculescu and Li \cite{BCL} and the deterministic prevalence theorem of Goel \cite{Goel}. The latter allows arbitrary rough exterior data by shooting in the directions growing faster than the desired error rate. Such a choice at the initial time would use future noise. Moreover, to rule out continuous selection we need estimates on \emph{every} solution from each approximating datum. We obtain these by constructing an unstable background with a bound on its entire linearized evolution. The centered energy argument then needs no shooting. We give the details of the deformation, since controlling a single known unstable mode would not suffice.

\section{A small positive maximal growth exponent}\label{sec:profile}

We use similarity variables $\tau=\log t,\ y=x/\sqrt t$. The viscosity in the construction is initially $\nu>0$. A periodic solution $U$ of
\[
 \partial_\tau U=\nu\Delta U+\tfrac12(y\cdot\nabla+1)U-\PP\diver(U\otimes U)
\]
gives a discretely self-similar solution $t^{-1/2}U(\log t,x/\sqrt t)$.
Write $S_U(\tau,\sigma)$ for the linearized evolution, replacing $U\otimes U$ by $U\otimes f+f\otimes U$ and the linear terms by those on $f$. Here and throughout this section the evolution acts on \emph{all} solenoidal $L^2(\R^3)$, complexified for spectral questions.

\begin{proposition}\label{prop:profile}
At viscosity one there exist such a smooth profile $U$ of period $P>0$, a number $0<\lambda<1/8$ which can be chosen arbitrarily small, and a real solution $e^{\lambda\tau}B(\tau)$ of the linearization such that
\begin{align}
 \|S_U(\tau,\sigma)\|&\le C_\beta e^{\beta(\tau-\sigma)}
       &&(\tau\ge\sigma,\ \beta>\lambda),\label{eq:maxgrowth}\\
 \inf_\tau\|B(\tau)\|_{L^2(B_{R_*})}&>0 &&\text{for some } R_*<\infty .
\end{align}
The range of $B$ is relatively compact in every $H^k$. The velocity
$u_*(t,x)=t^{-1/2}U(\log t,x/\sqrt t)$ has a nonzero discretely homogeneous datum $A$, smooth off zero, with $|\nabla^j A(x)|\le C_j|x|^{-1-j}$. In similarity variables the difference from its heat evolution is continuous periodic in $H^2$. The spatial derivatives of $U$ of each fixed order are bounded.
\end{proposition}

\subsection{Continuing the unforced profiles}

We detail the parameter issue in using Buckmaster, Coiculescu and Li \cite{BCL}. We use their Proposition 2.1 for the existence of a profile with \emph{one} growing mode. Their Section 19 permits faster modes, so that proposition alone does not imply \eqref{eq:maxgrowth}. We use their construction of the background in Sections 3--7 and of the growing mode at one endpoint in Section 18.

We specify the order of choices. In the notation of \cite[Sections 7.3 and 18.2--18.3]{BCL} choose $0<d_-<\gamma/3<d_+$ and choose the window exponents of (7.22), here called $a_0,b_0$, small enough that
\[
 \zeta=\min\{a_0/2,b_0/2,1,2/539-N(a_0+b_0)\}>0,
\]
where $N$ is the fixed power in that estimate. The windows used in Section 18.2 can be chosen separately. In its choice of $m_0$ take $m=m_0$ so small that also $m<d_-\zeta/2$ and $2m<3d_-/11$. Choose the transverse accuracy exponent larger than $2m$ and the losses there. The flat construction realizes this loss by taking $\Sigma$ sufficiently large and then $a'$ small in (7.17)--(7.19).

Take one sufficiently late member of the sequence in \cite[Section 18]{BCL}. Fix its viscosity $\nu$, cell length $c=\nu^{-2}$ and planar train. Keep all the flat choices of their Section 7, including the particular right inverse and the inlet basis, fixed at this member. Write $R_0$ for the lifting radius there. We claim that we may continue their choice of exact background to every $R\ge R_0$, with period $P_R=2c/R$. With $\rho=|y'|$ the cylindrical radius the properties we need are
\begin{align}
 R&\longmapsto U_R(P_R\,\cdot,\cdot)
          \quad\text{continuous in }C(\R/\mathbb Z; C_0(\R^3)),\label{eq:urcont}\\
 \sup_{R\ge R_0}\|U_R\|_{L^\infty_\tau W^{1,\infty}_y}&<\infty,\qquad
 \lim_{L\to\infty}\limsup_{R\to\infty}
 \sup_{\tau,\ \rho\notin[R/L,LR]}|\nabla U_R(\tau,y)|=0.\label{eq:urrings}
\end{align}
Here $C_0$ denotes continuous functions tending to zero at infinity. The datum and heat remainder assertions of the proposition hold separately at each $R$.

First check uniformity. We use the equation \emph{before} imposing any spectral condition, with the two adjustable inlet coordinates retained. Set $\epsilon=1/R$, $\epsilon_0=1/R_0$. In the notation of \cite[(7.3), (7.19)--(7.23)]{BCL}, $p=11/4$ and the fixed source space in chart coordinates is
\[
 X=L^p(s^{-9/8}\,ds\,dq/c\,d\eta),\qquad
 s=R^2/\rho^2,\quad q=R\log(\rho/R)+R\tau/2\pmod c,\quad
 \eta=R y_3/\rho .
\]
Here $s>0$, $q$ runs around the length-$c$ circle and $\eta\in\R$. Only in the background construction we work with real radial and axial component pairs, independent of azimuth and without swirl. Body sources in $X$ have no divergence constraint. The lift $b\mapsto\sqrt s\,b$ in the cylindrical frame multiplies the norm by $(\pi R^2)^{1/p}$ in physical similarity coordinates with normalized phase. Their flat row on $X\times\R^2$ has a fixed right inverse $J:X\to X\times\R^2$, $A_0 J=I$, with norm at most $M=\operatorname{poly}(\nu^{-1})e^{m/\nu}$ for any fixed small $m>0$ (choose it first as in their Section 7.3). Their curved row is
\[
 A_\epsilon(f,\alpha)=(I+K_\epsilon)f+C_\epsilon\alpha .
\]
Here $K_\epsilon$ is the interaction of the raw lift with the free projected response, in unprojected source coordinates, and $C_\epsilon$ is the complete linear inlet source. In particular the first output of the inverse is another body source. Its free projected response is in the solenoidal graph space. The inlet velocity itself need not be in the physical $L^p$ space.

Although the parameters in their statement have $-\nu\log\epsilon$ in a compact interval, the following use of their estimates is uniform for $0<\epsilon\le\epsilon_0$. Freeze the observation box of (7.22) at the original $\epsilon_0$: lower and upper ages $\epsilon_0^{a_0},\epsilon_0^{-b_0}$ and the corresponding transverse width there. The young and old output errors are bounded by a polynomial in $\nu^{-1}$ times $\epsilon_0^{a_0/2}$ and $\epsilon_0^{b_0/2}+\epsilon$, respectively, by (6.13), (7.21) and the young estimate just after (7.21). The transverse tail bound from (3.14) uses only this box and the planar train. On the box the estimate (6.14) and the calculation following it cost a fixed polynomial in the box parameters times $\epsilon^{2/539}+\epsilon$. The inlet difference is $O_\nu(\epsilon)$ with polynomial cost by (7.20). In particular the power $\epsilon^{2/539}$ on the box only pays the fixed cost $\epsilon_0^{-N(a_0+b_0)}$ up to polynomial factors in $\nu^{-1}$. Thus the same upper bound in (7.22) evaluated at $\epsilon_0$ works throughout, enlarging fixed constants if necessary. More explicitly, write $\mathcal P_\nu$ for a polynomial bound in $\nu^{-1}$ which may change from line to line. For a tail accuracy exponent $D_0>2m$, the bound just obtained is
\begin{align*}
 \|(A_\epsilon-A_0)J\| &\le
 \mathcal P_\nu e^{m/\nu}
 \big(\epsilon_0^{a_0/2}+\epsilon_0^{b_0/2}+
 \epsilon+\epsilon_0^{-N(a_0+b_0)}\epsilon^{2/539}+e^{-D_0/\nu}\big)\\
 &\le \mathcal P_\nu\big(e^{-(d_-\zeta-m)/\nu}+e^{-(D_0-m)/\nu}\big).
\end{align*}
Here $\epsilon_0\le e^{-d_-/\nu}$ for sufficiently late sequence members by Section 18.3. Both exponents are strictly favorable. Thus for the chosen late member, uniformly in $\epsilon$,
\[
 \|(A_\epsilon-A_0)J\|\le 1/2,\qquad
 J_\epsilon=J[I+(A_\epsilon-A_0)J]^{-1}.
\]
This is the selection used at the original endpoint. There is no need to continue the mode or to preserve its multiplier.

We spell out the estimates on the physical side. Write $Y_p=L^p(d\tau/P_R\,dy)$ over a period, $\mathcal T=\partial_\tau-y\cdot\nabla/2$, $\mathcal L_0=\mathcal T-\nu\Delta-1/2$. For $\mathcal L_0 v=\PP F$, Lemmas 6.1--6.2, the spatial Calder\'on--Zygmund inequality and $p>5/2$ give
\begin{equation}\label{eq:graph}
 \|v\|_\infty+\|v\|_{\mathcal D}\le\mathcal P_\nu\|F\|_{Y_p},
 \qquad \|v\|_{\mathcal D}=\|v\|_{Y_p}+\|\mathcal T v\|_{Y_p}
                  +\|\nabla v\|_{Y_p}+\|\nabla^2v\|_{Y_p}.
\end{equation}
The bound is independent of $0<P_R\le1$: the local heat embedding in Lemma 6.2 uses an interval of unit length, whose integrated $p$th powers cost at most $1+P_R$ times the normalized phase average. Thus there is no loss in passing to uniform norm for the free response.

The background contraction uses this physical graph and the norm of $(w,R^{2/p}\alpha)$, where $w$ is the free projected velocity associated to the first output of $J_\epsilon$. The bound (7.23) follows with the same constant since the norm factors cancel. The residual is at most $C_\nu\epsilon^{3/11}$ by Proposition 5.1. The quadratic bound from Lemmas 6.1--6.2 and (7.20) is independent of $R$ in this norm. All $C_\nu$ in these three bounds apart from the inverse loss $M$ cost at most fixed powers of $\nu^{-1}$. In detail, put $L=\mathcal P_\nu e^{m/\nu}$ for the bound on the physical right inverse and $\delta_R=\mathcal P_\nu R^{-3/11}$ for the residual bound. The map given by applying the right inverse to minus the residual and quadratic terms maps the ball of radius $2L\delta_R$ into itself with Lipschitz constant at most
\[
 4\mathcal P_\nu L^2\delta_R\le
 \mathcal P_\nu\exp\big(-(3d_-/11-2m)/\nu\big)<1/2 .
\]
This is (7.24) throughout the ray, with no uniformity needed in the construction of the growing mode.

Here are details for its upgrade to (7.25). Write $V=U_{\mathrm{raw},R}+E_\epsilon\alpha$, with $E_\epsilon$ the inlet lift, and $U_R=V+w$. From now on constants may depend on the fixed $\nu$. We have $\|w\|_{\mathcal D}+\|w\|_\infty+R^{2/p}|\alpha|\le C_\nu R^{-3/11}$. The residual of $V$ and its first spatial derivatives in $Y_p$ are bounded by
\[
 C_\nu\big(R^{-3/11}+R^{2/p}(|\alpha|+|\alpha|^2)\big)
       \le C'_\nu R^{-3/11}
\]
by Proposition 5.1 and (7.20), including the quadratic inlet bound. The first two spatial derivatives and values of $V$ are bounded independently of $R$ by the same lift formulas (the velocity inlet itself is used in uniform norm). Differentiate
$\mathcal L_0 w=-\PP[F_V+V\cdot\nabla w+w\cdot\nabla V+w\cdot\nabla w]$
with $F_V$ the unprojected residual. The product of two first derivatives costs at most $C\|w\|_\infty\|\nabla^2w\|_{Y_p}$ in $Y_p$ by spatial interpolation and integration in phase. All remaining terms after differentiation cost $O_\nu(R^{-3/11})$ directly. Since
$\partial_j\mathcal L_0=(\mathcal L_0-1/2)\partial_j$, we put $\partial_j w/2$ on the right and apply \eqref{eq:graph} at shift zero to $\partial_j w\in Y_p$, using distributional uniqueness in Lemma 6.1. This gives
\[
 \|U_R-U_{\mathrm{raw},R}\|_{L^\infty_\tau W^{1,\infty}_y}
       \le C(\nu) R^{-3/11}.
\]
The spatial bootstrap there and Section 7.4 give the smooth datum estimates, nonvanishing and heat remainder for each fixed $R$. In the raw formula of Proposition 5.1 the velocity is $\sqrt s(v_1 e_\rho+(v_2+\epsilon H)e_3)$. At young ages the derivatives are $O_\nu(s)$ by its differentiation formulas and the smooth train bounds, including transverse weights. At old ages use (7.21), giving $O_\nu(s^{-1/2}+\epsilon)$ for the field and first derivatives. These estimates prove \eqref{eq:urrings}.

For clarity we justify continuity, locally about any finite $R$. Identify the phase by $\theta=\tau/P_R$. The lifts between $X$ and physical $L^p(d\theta\,dy)$ and their inverses are strongly continuous on the no-swirl spaces. This follows on continuous data supported away from the axis and age endpoints by the displayed chart, then by density and the exact norm factors. In physical coordinates the free projected response is
\[
 f\longmapsto \int_0^\infty T_\nu(h)\PP f(\theta-h/P_R)\,dh,\qquad
 T_\nu(h)v=e^{h/2}(e^{\nu(e^h-1)\Delta}v)(e^{h/2}\cdot).
\]
It is strongly continuous into $L^p$ with first spatial derivatives, and into uniform norm: for smooth compact spatial data with smooth phase dependence this follows from exponential $L^p$ decay, the integrable $h^{-1/2}$ gradient cost at zero and the heat estimate at large $h$. Pass by density using Lemmas 6.1--6.2. In particular the response is continuous in phase with values in $C_0$. The raw coefficients and first derivatives are uniformly bounded and pointwise continuous in the parameter. The residual and inlet sources vary continuously in physical $L^p$ by the integrable bounds of Proposition 5.1 and (7.20) (in the fixed chart the residual is a finite sum of powers of $\epsilon$ times fixed functions). The inlet velocities themselves and their first derivatives are continuous in uniform norm by the cutoff in age, transverse decay and the factor $\sqrt s$ at zero. These facts give strong continuity of the rows and hence of $J_\epsilon$ by the uniform Neumann series. They also give continuity of every iterate of the nonlinear correction: products of two graph terms use uniform convergence of one factor and $L^p$ convergence of the differentiated factor. For an inlet times a graph term use the uniform inlet bounds, and for two inlet factors use the quadratic estimate and explicit lift in (7.20). The raw field itself has uniform spatial tails locally in $R$ by the small-age and transverse bounds (at large ages the transverse weight is in $\eta/\sqrt s=y_3$). Uniform convergence of the iteration now gives \eqref{eq:urcont}.

\subsection{Stability for large radius}

Set $C=\sup_R\|U_R\|_{L^\infty_\tau W^{1,\infty}}$ with operator norm on gradients. Fix $L$ so that for all sufficiently large $R$ the gradient outside $[R/L,LR]$ in cylindrical radius has norm at most $1/16$. Choose a positive bounded smooth nondecreasing $F$ on $[0,\infty)$ equal to one near zero, constant for large arguments, with $sF'(s)\ge 4C F(s)$ on $[1/L,L]$ (integrate a nonnegative smooth cutoff times $4C/s$ in $\log F$). Put $m(y)=F(\rho/R)$. Its first and second derivatives are $O(R^{-1})$ and $O(R^{-2})$. The constants may be very large but are independent of $R$.

For a real solution $f$ of the linearization, put $p=\mathcal R(U_R\otimes f+f\otimes U_R)$, so $\|p\|_2\le C'\|f\|_2$. Testing against $mf$ gives
\begin{align*}
 \tfrac12\partial_\tau\int m|f|^2+\nu\int m|\nabla f|^2
 &= -\tfrac14\int (m+y\cdot\nabla m)|f|^2-\int m f\cdot(f\cdot\nabla)U_R\\
 &\quad+\tfrac12\int(\nu\Delta m+U_R\cdot\nabla m)|f|^2
 +\int p f\cdot\nabla m .
\end{align*}
The first line on the right is at most $-3\int m|f|^2/16$ and the second costs $O(R^{-1})\int m|f|^2$. This proves exponential decay in the weighted norm, also by parts for complex solutions. The calculation holds on bounded time intervals by first cutting off at spatial infinity, since the extra factor $y$ on the cutoff gradient is bounded and $f$ is in the energy class. The latter follows on such intervals by undoing the change to similarity variables and applying the heat energy estimate with bounded coefficients. In particular the period map has spectral radius strictly below one for large $R$, with no symmetry requirement on the perturbation.

\subsection{Crossing the spectral threshold}

By the preceding subsection, we may fix a single finite radius $R_1>R_0$ at which the period map $M_{R_1}$ has spectral radius strictly below one. All spectral continuation and intermediate-value steps below take place on the compact finite segment $R\in[R_0,R_1]$, where the period satisfies $2c/R_1\le P_R\le 2c/R_0\le 1$ and the free spectral radius $e^{-P_R/4}$ stays uniformly bounded above by $\exp(-c/(2R_1))<1$; no limit $R\to\infty$ or $P_R\to0$ is taken in this subsection.

Write $M_R=S_{U_R}(P_R,0)$. We claim
\[
 M_R=T_\nu(P_R)+K_R,\qquad K_R\ \text{compact and norm continuous in }R\in[R_0,R_1] .
\]
Indeed, on $0\le\sigma\le\tau$ the integral equation is
\[
 f(\tau)=T_\nu(\tau-\sigma)f(\sigma)-
 \int_\sigma^\tau T_\nu(\tau-r)\PP\diver\big(U_R(r)\otimes f(r)+f(r)\otimes U_R(r)\big)\,dr .
\]
The free norm is $e^{-h/4}$ and the operator on tensors has norm at most $C_\nu e^{-h/4}(e^h-1)^{-1/2}$ at lag $h>0$. Iteration gives the unique evolution by the convergent Volterra series, bounded uniformly on intervals of bounded length. For positive lag the operator following multiplication by $U_R$ is compact and norm continuous jointly in lag, phase and $R$. Cutting the coefficient off on a large ball gives a Hilbert--Schmidt kernel by the heat multiplier, continuous in this norm even with the output dilation. The tail follows from \eqref{eq:urcont}. In each iterated integral rescale times to fractions of the period $P_R$. The rightmost free factor is only strongly continuous, but its adjoint is too, so composition on the left with a compact operator gives norm continuity off the diagonals at each fixed finite $R\in[R_0,R_1]$. Each ordered time gap contributes at worst $C_\nu$ times the inverse square root of the gap and the scaling Jacobian to the unit simplex supplies $P_R^n$, so the $n$-fold Volterra term has operator norm at most
\[
 \frac{(C_\nu \Gamma(1/2))^n P_R^{n/2}}{\Gamma(1+n/2)},
\]
which is summable uniformly for $0<P_R\le 1$ (and hence on $[R_0,R_1]$). Dominated convergence in the Volterra series proves the claim.

For $|z|>e^{-P_R/4}$ the free resolvent is strongly continuous in $R$ by its series, converging uniformly on compact contours in its exterior in a neighborhood of each $R\in[R_0,R_1]$. Therefore
\[
 I-(z-T_\nu(P_R))^{-1}K_R
\]
varies in norm, locally uniformly in $z$, and is identity minus compact. Analytic Fredholm theory gives isolated eigenvalues of finite multiplicity in this exterior region. An isolated eigenvalue persists inside any small enclosing circle under sufficiently small parameter changes: the actual resolvent on the circle is strongly continuous by the factorization, hence the contour projection stays nonzero on a fixed vector in its original range. Conversely, a compact subset of the exterior resolvent set remains free of spectrum locally. Together with local norm bounds on $M_R$ this proves continuity of
\[
 R\longmapsto P_R^{-1}\log\max(1,r_{\rm sp}(M_R))
 \qquad (R\in[R_0,R_1]).
\]

At $R_0$ this quantity is positive by \cite[Section 18, Proposition 2.1]{BCL}: their periodic energy mode gives a mild solution by the heat energy estimate on positive strips, so it witnesses growth and supplies a lower bound for the spectral radius of $M_{R_0}$ on the full solenoidal energy space (equality with the maximal multiplier is neither needed nor asserted). At $R_1$ the function vanishes. By the intermediate value theorem on $[R_0,R_1]$, choose an intermediate value $0<\lambda<\min(\sigma_n,1/8)$, with $\sigma_n$ the growing exponent at $R_0$, and fix the corresponding profile and period. The spectral radius formula and the bounded evolution over partial periods at both ends give \eqref{eq:maxgrowth}, uniformly in the initial phase.

Take an eigenvector of the period map with multiplier $e^{\lambda P+i\omega}$. Evolve and extend by the multiplier to all times. After removal of $e^{\lambda\tau}$, its values are rotations by $e^{in\omega}$ of values on one period. For a real multiplier use a real eigenvector. Otherwise the real and imaginary parts at the start are linearly independent and stay so, since a vanishing combination would also vanish at the period end. Thus the real part $B$ after removal of the growth factor has compact closure avoiding zero in $L^2$, giving the uniform ball bound. Parabolic smoothing gives compact closure in $H^k$ for each $k$: on an earlier positive strip in physical variables the coefficients have bounded spatial derivatives of all orders, so successive differentiated heat energy estimates on nested strips give continuity in $H^k$. Finally $U(\tau,y)\mapsto \nu^{-1/2}U(\tau,\sqrt\nu\, y)$ and the same change on the modes conjugate the evolution to viscosity one, preserving the growth rates. This proves Proposition~\ref{prop:profile}.

\section{One localized trace and different approaches to it}\label{sec:cut}
Write $X(t,x)=t^{\lambda-1/2}B(\log t,x/\sqrt t)$ using Proposition~\ref{prop:profile}. The fields below can be centered at any point by translation, without any symmetry hypothesis on the noise. On the torus $\T^3$ we take $\rho<1/8$ so that $B_\rho$ lies inside a single Euclidean coordinate chart centered at the translation point.

\begin{proposition}\label{prop:cut}
For every sufficiently small $\rho>0$ there are smooth solenoidal fields $V_b(t)$ for $0<t\le1$, $0\le b\le1$, supported in $B_\rho$ and equal to $u_*+bX$ on $B_{\rho/4}$, on either domain. They satisfy
\begin{gather*}
 |V_b(t,x)|\le C(\sqrt t+|x|)^{-1},\qquad
 \|\nabla V_b(t)\|_2\le C t^{-1/4},\qquad
 \|V_b(t)-\psi\|_2\le Ct^{1/4},\\
 (\partial_t-\Delta)V_b+\diver(V_b\otimes V_b)+\nabla p_b
 =\diver D_b,\qquad
 \int_0^t\|D_b(s)\|_2^2\,ds\le C(t+t^{1/2+4\lambda}).
\end{gather*}
Here $p_b=\mathcal R(V_b\otimes V_b-D_b)$ up to spatial constants, and all constants are uniform in $b$. The common trace $\psi$ can be made arbitrarily small in $H^s$ for every fixed $0\le s<1/2$, and $V_b(t)\to\psi$ in each of these spaces.
\end{proposition}

\begin{proof}
First we establish
\begin{equation}\label{eq:profiletails}
 |u_*(t,x)|+|X(t,x)|\le C(\sqrt t+|x|)^{-1},\quad 0<t\le1 .
\end{equation}
The two profiles have relatively compact range in $L^4$ and $C_0$ by the heat remainder, the bounds on $A$ and Proposition~\ref{prop:profile}. Work in physical variables with an arbitrary common phase shift $\theta$ in the profiles, retaining the factor $t^\lambda$ in the mode. Their mild equations start at zero time with data $A_\theta=e^{\theta/2} A(e^{\theta/2}\cdot)$ and zero respectively. Indeed the remainders from the heat evolutions have norms $O(t^{1/4})$ in $L^2$ and the stresses have $L^2$ norms $O(t^{-1/4})$, so one can pass to zero from a positive starting time. All bounds are uniform in the phase by periodicity of the background, discrete homogeneity and compactness for the mode.

Let $m(r)$ be the joint supremum of the profile magnitudes over all phases and $|y|\ge r$. At physical time one the heat part is bounded there by $C/r$ for $r\ge2$. The kernel $K_h$ of $e^{h\Delta}\PP\diver$ satisfies $|K_h(z)|\le C(\sqrt h+|z|)^{-4}$ by the Gaussian derivative bounds, writing the inverse Laplacian term as the integral of third heat derivatives from $h$ to infinity. In the time integral, the input on $|x|\le r/2$ therefore contributes at most $C r^{-5/2}\int_0^1 s^{-1/4}ds$ by Cauchy--Schwarz. On the exterior one factor is bounded by $s^{-1/2}m(r/2)$ and the other has $L^4$ norm at most $s^{-1/8}o_{r\to\infty}(1)$ by uniform tails. Since $\|K_{1-s}\|_{4/3}\le C(1-s)^{-7/8}$, we have $m(r)\le C/r+o(1)m(r/2)$. Dyadic iteration gives \eqref{eq:profiletails}.

Set $f=u_*+bX$, $Q=f\otimes f-b^2X\otimes X$, $\pi=\mathcal R(Q)$ in $\R^3$. Then
\[
 (\partial_t-\Delta) f=-\diver Q-\nabla\pi,\qquad
 \|f(t)-A\|_2\le Ct^{1/4},\quad \|\nabla f(t)\|_2\le Ct^{-1/4}.
\]
For the last two bounds rescale the mode and the heat remainder. At unit heat time $e^\Delta A_\theta-A_\theta$ is uniformly square integrable by local integrability and the derivative bound at infinity (Taylor expansion on $B_{|y|/2}(y)$), and $\nabla e^\Delta A_\theta$ is uniformly in $L^2$ by the same argument. On each fixed closed annulus away from zero, $\pi$ is bounded uniformly in time in spatial $L^2$: use the $L^2$ Riesz bound on a larger annulus, and integrate the kernel estimate $C|x-y|^{-3}$ against $C|y|^{-2}$ on its complement. On such an annulus $O$,
\begin{equation}\label{eq:ann}
 \int_0^t\big(\|\nabla f\|_{L^2(O)}^2+
                 \|\partial_t f\|_{H^{-1}(O)}^2\big)\,ds\le C_O t .
\end{equation}
Indeed test the equation of $f-A$ by $\zeta^2(f-A)$ with $\zeta$ supported on a larger annulus and equal to one on $O$. The fluxes $Q,\pi I,\nabla A$ and $f-A$ are bounded in $L^2$ there. Young's inequality absorbs half of $\|\zeta\nabla(f-A)\|_2^2$, with zero initial difference in the limit. The time derivative estimate follows from the equation.

Choose a smooth cutoff $\chi$ equal to one on $B_{\rho/3}$, supported inside $B_{2\rho/3}$, and put
\[
 V_b=\chi f-\mathcal B(\nabla\chi\cdot f),\qquad
 \psi=\chi A-\mathcal B(\nabla\chi\cdot A).
\]
Here $\mathcal B$ is a compactly supported right inverse to divergence on mean-zero sources in the fixed transition region, with outputs in the annulus $\rho/4<|x|<\rho$. Both sources have integral zero by distributional solenoidality. We use boundedness in $L^\infty$, $L^2$, $H^1$ and $H^{-1}$, with no derivative gain needed. To see this cover the transition region by finitely many open rectangular boxes compactly inside the annulus with connected overlap graph. Split by a smooth partition and transfer the means up a spanning tree by fixed smooth unit-integral bumps in the overlaps. On a box let $P_i$ replace the dependence on coordinate $i$ by a smooth compact unit-mass bump times the integral in that coordinate. Decompose a piece $h$ as
\[
 (I-P_1)h+(I-P_2)P_1h+(I-P_3)P_2P_1h
\]
and take the primitive of term $i$ along coordinate $i$ from the lower face. It vanishes near both faces and remains compactly supported in the other variables. Integration on bounded intervals gives the first three bounds. The adjoint uses the reverse primitive and transposed averaging, bounded in $H^1$ on the box. Multiplication by the original partition cutoffs before extension gives the negative norm estimate by duality. The construction preserves smoothness.

This yields all stated velocity bounds, using \eqref{eq:ann} for time integrals and the global gradient bound at fixed times. Extend by periodicity on the torus when applicable. The integral of a compactly supported solenoidal field vanishes by testing its divergence against coordinate functions on its support. For the pressure take initially $\chi\pi$. Writing $c=\mathcal B(\nabla\chi\cdot f)$, the residual minus $\diver(\chi b^2 X\otimes X)$ equals
\[
 -(\partial_t-\Delta)c-2\nabla\chi\cdot\nabla f-f\Delta\chi
 +(Q+\pi I)\nabla\chi+\diver(V_b\otimes V_b-\chi f\otimes f).
\]
This is supported on the fixed annulus and bounded in squared $L^2(0,t;H^{-1})$ norm by $Ct$. Indeed the time derivative of the correction uses \eqref{eq:ann}, the Laplacian uses its integrated $H^1$ bound, and the cutoff derivatives and remaining fluxes use \eqref{eq:profiletails}, \eqref{eq:ann} and the annular pressure bound. On the torus this remainder has mean zero. On either domain it is the divergence of an $L^2$ tensor with the same bound up to a constant: test against functions with unit $L^2$ gradient, using Poincar\'e on the torus and a fixed cutoff with the homogeneous Sobolev inequality on $\R^3$, then use Hilbert space duality. This choice can be made linearly by projection onto the closure of gradients. Finally $\|X\otimes X\|_2\le Ct^{2\lambda-1/4}$. Taking divergence in the resulting equation identifies $p_b$ as stated.

For $0\le s<1/2$, differences of $V_b$ at any two times in $[t/2,t]$ cost at most $C_s t^{(1-2s)/4}$ in $H^s$ by interpolation. Summation proves the trace assertion. We may shrink the support by arbitrarily large powers of $e^{P/2}$ by dilating the cutoffs and the boxes, using discrete homogeneity of $A$. The new trace is $\ell^{-1}\psi(x/\ell)$ for $\ell=e^{-nP/2}$, whose $H^s$ norm is $O_s(\ell^{1/2-s})$ by scaling on $\R^3$ and bounded localization to the torus.
\end{proof}

\section{Energy estimates, removal of the noise and compactness}\label{sec:stochastic}

Write $\|\cdot\|_p$ for spatial norms, $\|\cdot\|_{\rm HS}$ for the
Hilbert--Schmidt norm, and
\[
 \mathcal E_t(f)=\sup_{0\le s\le t}\|f(s)\|_2^2+
                  \int_0^t\|\nabla f(s)\|_2^2\,ds.
\]
Constants in the probabilistic bounds may depend on the coefficient
and an upper bound on the initial norm. Time here starts at zero.

\begin{lemma}\label{lem:noise}
Assume the weak equation and the pathwise global It\^o energy
inequality from time zero. Put $B=G(u)$ and
\[
 Z(t)=\int_0^t e^{(t-s)\Delta}B(s)\,dW_s .
\]
For $p\ge1$ and $T<\infty$, $\E\mathcal E_T(u)^p\le C_{p,T}$.
The process $Z$ has continuous paths in $H$. Given $0<\delta<1$
and $M\ge1$, with probability at least $1-C_\delta/M$,
\begin{equation}\label{eq:noisebounds}
 \mathcal E_1(u)\le M,\qquad
 \mathcal E_t(Z)\le M t^{1-\delta},\qquad
 \int_0^t\|Z(s)\|_4^8\,ds\le M t^{2-\delta}
 \quad(0<t\le1).
\end{equation}
Pathwise, $v=u-Z$ satisfies
\[
 \partial_t v-\Delta v+\diver(u\otimes u)+\nabla p_u=0,
 \qquad p_u=\mathcal R(u\otimes u).
\]
Put $A=u\otimes u-v\otimes v$ and $e_v=|v|^2/2$.
For $\chi=1$, and also for every smooth nonnegative compactly
supported spatial weight $\chi$ if the solution is suitable,
\begin{equation}\label{eq:subtracted}
\begin{aligned}
 \int_D \chi e_v(t)+\int_0^t\!\int_D\chi|\nabla v|^2
 &\le\int_D\chi e_v(0)+\int_0^t\!\int_D
   \big[e_v\Delta\chi+(e_v+p_u)v\cdot\nabla\chi\\
 &\hspace{40mm} +A:\nabla(\chi v)\big].
\end{aligned}
\end{equation}
Here $A:\nabla f=\sum_{i,j}A_{ij}\partial_j f_i$.
\end{lemma}

\begin{proof}
Let $I_t=\int_0^t\|B(s)\|_{\rm HS}^2\,ds$ and
$N_t=\int_0^t\langle u,B\,dW\rangle$. The energy inequality gives
$\mathcal E_t(u)\le C(\|u(0)\|_2^2+I_t+\sup_{s\le t}|N_s|)$.
For localization stop when $I_t+\sup_{s\le t}|N_s|$ reaches an
integer $m$, at time $\tau_m$. This continuous control avoids
any assumption of continuity of the norm of $u$.
Since $[N]_t\le\mathcal E_t(u)I_t$, the
Burkholder--Davis--Gundy and Young inequalities bound the contribution
of the martingale to the $p$th moment by
$\frac12\E\mathcal E_{t\wedge\tau_m}(u)^p+C_p\E I_{t\wedge\tau_m}^p$.
Linear growth bounds the last expectation by
$C_{p,T}\int_0^t(1+\E\mathcal E_{s\wedge\tau_m}(u)^p)\,ds$.
Gronwall's inequality and passage to the limit give the moment bound.

The heat equation with zero initial value gives
$\E\mathcal E_t(Z)\le C\E I_t\le Ct$ for $t\le1$ by the same stochastic
estimate. One can first smooth $B$ in space, apply It\^o's formula,
then apply the bound to differences to obtain convergence in
$L^2(\Omega; C([0,T];H)\cap L^2(0,T;H^1))$.
For $0<q\le1$ use the embedding $H^{3/4}\subset L^4$
and the heat norm from $L^2$ to $H^{3/4}$ to get
\[
 \E\|Z(q)\|_4^8\le C\E\left(\int_0^q
          (q-s)^{-3/4}\|B(s)\|_{\rm HS}^2\,ds\right)^4\le Cq .
\]
Integrate and apply Markov's inequality at $t=2^{-j}$,
$j\ge0$, using thresholds smaller by a factor four.
Monotonicity between these times and summability of $2^{-j\delta}$
give \eqref{eq:noisebounds}.

We detail the energy subtraction, since $|u|^2|\nabla Z|$ need
not be integrable on the available bounds. On each finite interval
$Z\in L^8_tL^4_x$ almost surely by the same estimates, and $u,v$
belong to $L^{8/3}_tL^4_x$ by energy interpolation. Thus $A\in L^2_{t,x}$.
Use spatial smoothing, denoted by a superscript $h$, and set
$C_h=(u\otimes u)^h-u^h\otimes u^h$.
For $u^h$ the exact weighted It\^o energy identity has the additional
term $\int C_h:\nabla(\chi u^h)$ on its right, with pressure $p_u^h$
and noise $B^h$. For $v^h$ the ordinary identity has the form
\eqref{eq:subtracted} with $A$ replaced by
$u^h\otimes u^h-v^h\otimes v^h$, pressure $p_u^h$, and the additional
term $\int C_h:\nabla(\chi v^h)$. Both additional terms are integrated
in space and time. Their difference tends to zero, since
\[
 \int C_h:\nabla(\chi Z^h)
 =-\int \chi Z^h\cdot
       \big[((u\cdot\nabla)u)^h-(u^h\cdot\nabla)u^h\big]
\]
and the bracket converges strongly to zero in $L^{8/7}_tL^{4/3}_x$.
All other integral terms converge by spatial smoothing in the
indicated spaces, including $L^3_{t,x}$ for velocities and
$L^{3/2}_{t,x}$ for pressure. Stochastic integrals converge uniformly
in probability by the moment bounds and convergence of their
integrands in mean square. Each endpoint energy converges by spatial
$L^2$ approximation. The limsup of the additional term for $u^h$
is nonpositive along an almost surely convergent subsequence by the
assumed inequality. This proves \eqref{eq:subtracted} first on a
countable dense family of weights and times, then for all by weak
continuity, lower semicontinuity and approximation of the weights.
\end{proof}

\begin{proposition}\label{prop:laws}
Global suitable solution laws exist for every datum in $H$.
Given such laws for a sequence of data converging strongly in $H$,
one can pass to a subsequence and realize the velocities jointly
so that, almost surely on every finite interval, they converge
strongly in space-time $L^2$ and uniformly in time against each
fixed $L^2$ test. The limiting velocity has a global suitable
solution law for the limiting datum.
\end{proposition}

\begin{proof}
We allow both exact solutions and approximations in which only the
advecting velocity is smoothed. Write $b_n=u_n$ or
$b_n=J_{h_n}u_n$ for spatial mollification with $h_n\downarrow0$.
The pressure is $p_n=\mathcal R(u_n\otimes b_n)$ and the energy
flux is $|u_n|^2 b_n/2+p_nu_n$.

\medskip\noindent\textbf{Approximation.}
For fixed $h>0$ the tensor $u\otimes J_hu$ is locally Lipschitz
from $H$ to spatial $L^2$ by the $L^\infty$ bound for $J_hu$.
Multiply it by a Lipschitz cutoff in the $H$ norm, one up to
radius $m$ and zero beyond $2m$, making this map globally Lipschitz.
For the linear heat equation with zero initial datum, prescribed
projected divergence flux $F$ and stochastic coefficient $B$,
It\^o's formula and the martingale bound above give
\[
 \E\mathcal E_t(f)\le C\E\int_0^t
          (\|F\|_2^2+\|B\|_{\rm HS}^2)\,ds
\]
for its solution $f$, first for spatially smoothed inputs and
then by completion. Applied to differences this gives a contraction
in adapted $L^2(\Omega;C([0,t];H))$ for $t$ small depending only
on $m,h,G$. Iterate to any horizon. The advector stays solenoidal,
so the global energy identity holds by smoothing and passage to
the limit, since the flux is in space-time $L^2$ for fixed cutoff.
The global moment estimate of Lemma~\ref{lem:noise} is uniform
in $m,h$. Local uniqueness up to exit follows from the same
difference estimate with inputs stopped at the common exit.
The exit probabilities on each bounded interval tend to zero as
$m\to\infty$, giving the global approximation without cutoff.
The same smoothing argument yields its local energy identity:
the pressure and the equation tensor $u\otimes J_h u$ are still
in space-time $L^2$ on each finite interval. The energy flux is
integrable there, by the boundedness of the mollified advector
and Cauchy--Schwarz for pressure times velocity. Thus it remains to prove compactness and closure.

\medskip\noindent\textbf{Local compactness.}
Fix $T<\infty$. Energy moments bound the drift
$\Delta u_n-\PP\diver(u_n\otimes b_n)$ in every finite moment
of $L^\infty_t H^{-3}_x$ by $H^3\subset W^{1,\infty}$.
The martingale increments in $H$ have moments of order $p\ge2$
bounded by $C_{p,T}|t-s|^{p/2}$. Thus the paths have uniformly tight
H\"older bounds into $H^{-3}$, for instance with exponent $1/4$,
by Kolmogorov's criterion. These bounds and the energy bounds
give tightness in $C_t H^{-3}_{\rm loc}\cap L^2_t L^2_{\rm loc}$.
Indeed use smooth cutoffs, compactness of bounded sets of $L^2$
with fixed compact support into $H^{-3}$, and Arzel\`a--Ascoli.
Interpolation against the $L^2_t H^1$ bound then gives the strong
local space-time assertion. This suffices on the torus.

\medskip\noindent\textbf{Tails in Euclidean space.}
A Lipschitz coefficient need not be spatially local. Put
\[
 F_R(t)=\sup_n\E\|\mathbf1_{\{|x|>R\}}u_n(t)\|_2^2 .
\]
Use a smooth spatial weight between zero and one, vanishing in
$B_R$ and equal to one outside $B_{2R}$, with derivatives of
orders one and two bounded by $C/R$ for $R\ge1$. In the expected
local energy inequality from zero this weight is allowed by a
further cutoff going to infinity. The derivative terms cost
$C_T/R$ by the energy moments, the resulting $L^3_{t,x}$ bounds
on both velocities and the $L^{3/2}_{t,x}$ bound on pressure.
Fix $L\ge1$ and take a smooth cutoff $\chi_L$ between zero and
one, equal to one on $B_L$ and supported in $B_{2L}$. Compare
$G(u_n)$ with $G(\PP(\chi_Lu_n))$. By contractivity of $\PP$,
\begin{align*}
 F_{2R}(t)&\le F_R(0)+C_T/R+
     2\operatorname{Lip}(G)^2\int_0^t F_L(s)\,ds\\
 &\quad+2\sup_n\E\int_0^T
 \|\mathbf1_{\{|x|>R\}}G(\PP(\chi_Lu_n))\|_{\rm HS}^2\,ds .
\end{align*}
Here the truncated output uses the full spatial $L^2$ target space.
For fixed $L$, the laws of $\PP(\chi_Lu_n)$ are tight in
$L^2(0,T;H)$ by local compactness. Applying $G$ gives tightness
in the time-square-integrable Hilbert--Schmidt space.
Tail truncations tend uniformly to zero on its compact subsets.
The higher moments give uniform integrability, so the last term
tends to zero. Also $F_R(0)\to0$ by strong convergence of the data.
Letting $R\to\infty$ first, then $L\to\infty$, gives by bounded
convergence $F_\infty(t)\le C\int_0^t F_\infty(s)\,ds$ for
$F_\infty=\lim_R F_R$. Thus $F_\infty=0$.
Integration gives uniformly vanishing mean space-time tails.
By Markov's inequality we can impose tail bounds $2^{-j}$
in space-time norm at increasing radii with arbitrarily small total
exceptional probability. Together with local compactness this
gives tightness in $L^2(0,T;H)$.

\medskip\noindent\textbf{Joint realization.}
Use the velocity spaces $C_t H^{-3}_{\rm loc}\cap L^2_t H$
on each integer horizon, together with the continuous real Wiener
coordinates in a fixed orthonormal basis of $K$, and the real
variables $\mathcal E_m(u_n)$ for integers $m\ge1$.
The energy is Borel in the velocity path: take the supremum over
rational times using lower semicontinuity of the norm,
and use lower semicontinuity of the integrated gradient functional
in space-time $L^2$.
The intersection spaces are Polish by identification with the closed
diagonal of distributions, and restrictions can be imposed on
countable products. Prokhorov's theorem and Skorokhod representation
give joint almost sure convergence along a subsequence. Denote the
represented pairs still by $(u_n,W_n)$ and the limit by $(u,W)$.
The auxiliary real variables give a pathwise uniform energy bound
on each horizon. Thus the gradients converge weakly in $L^2_{t,x}$,
and convergence against compact smooth tests extends uniformly in
time to each spatial $L^2$ test. In particular $u$ is weakly continuous
into $H$.

For each pair use its own joint past, excluding the auxiliary
variables. Independence of the Wiener increments from this past
passes by bounded continuous tests on restrictions through each
deterministic time. Thus the coordinates are Brownian also in
the limit, with the usual augmentation of the filtration.
Weak continuity and separability give progressiveness in $H$.

\medskip\noindent\textbf{Stochastic integrals and closure.}
Writing $B_n=G(u_n)$, consider the three integrands
\[
 B_n,\qquad B_n^*u_n,\qquad
       \big(k\mapsto u_n\cdot (B_n k)\big).
\]
Their target spaces are respectively $H$, $\R$ (by duality)
and $H^{-2}$, using $L^1\subset H^{-2}$ for the last one.
They converge almost surely in time $L^2$ of Hilbert--Schmidt
operators from $K$ by the Lipschitz bound, strong space-time
convergence and uniform pathwise $L^\infty_t H$ bound.

The corresponding stochastic integrals converge uniformly in
probability on each finite interval. Indeed, truncate to finitely
many Wiener coordinates and replace the integrand on each mesh
interval by its average on the preceding interval of equal length,
initially zero. These adapted sums converge uniformly almost surely
for fixed mesh and truncation. The errors in the time $L^2$ norm of
the integrands tend to zero uniformly in the sequence almost surely
by contractivity, density and compactness of a convergent sequence
together with its limit. For an error integrand $J$ the probability
that the integral exceeds $\eta$ in supremum norm is bounded by
\[
 \Prob\left(\int_0^T\|J\|_{\rm HS}^2\,ds>\rho\right)
      +4\rho/\eta^2
\]
by stopping and Doob's inequality. Letting $\rho$ decrease to zero
after approximation proves the claim. The same sums show that
the joint laws including the integrals are preserved under
representation, since the sums are measurable in each pair.
Pass to a common subsequence with almost sure uniform convergence
of the integrals on compact intervals.

Energy interpolation bounds the velocities in $L^{10/3}_{t,x}$,
so $u_n,b_n$ converge strongly in $L^3_{t,x}$, using also the
approximate identity property for $b_n$. Thus the pressures converge
strongly in $L^{3/2}_{t,x}$. The weak equation, all energy fluxes
and the quadratic variation corrections pass to the limit.
For the inequalities use lower semicontinuity for the dissipation
and for the final energy at every time. At time zero the data
converge strongly, and at almost every later starting time we
have strong $H$ convergence after a further subsequence by
space-time convergence. Equivalently one may first pass in
time distributions and then use Lebesgue times and weak continuity.
Local tests may be taken from a countable dense family, using
integration by parts in time against the continuous $H^{-2}$-valued
energy martingale. Strong initial attainment follows by weak
continuity and the global inequality from zero. This proves the
proposition.
\end{proof}

\section{A uniform estimate at the singular center}\label{sec:centered}

We adapt the centered compactness argument of \cite{Goel}.
The growth bound on the \emph{full} linearized evolution will make
every rescaled limit zero. There is no choice of unstable coordinates
to make. To use the argument for arbitrary solutions we measure the
right side of the energy inequality, which is continuous even when
the kinetic energy is only lower semicontinuous.

\begin{proposition}\label{prop:center}
Use Propositions~\ref{prop:profile} and~\ref{prop:cut}, with
$\lambda<a<2\lambda$, $d=1/2+2a<1$. Suppose $g\in H$ and
\[
 C_g=\sup_{0<r<1} r^{-3}\int_{B_r}|g|^2<\infty .
\]
Take a suitable solution from $V_b(\varepsilon)+J_\varepsilon g$,
where $J_\varepsilon$ is convolution by a nonnegative smooth
unit-mass kernel supported in $B_\varepsilon$.
Fix $M\ge1$ and $0<\delta<1-d$. Work on the paths with the
subtracted equation and energy inequalities of Lemma~\ref{lem:noise}
and the bounds
\[
 \mathcal E_1(u)\le M,\qquad
 \mathcal E_h(Z)\le M h^{1-\delta},\qquad
 \int_0^h\|Z\|_4^8\le M h^{2-\delta}\quad(0<h\le1),
\]
as in \eqref{eq:noisebounds}. There is $T>0$ such that
for every fixed $R\ge1$,
\begin{equation}\label{eq:center-out}
 \|u(t-\varepsilon)-V_b(t)\|_{L^2(B_{R\sqrt t})}
 \le C_R t^{d/2}\qquad(\varepsilon\le t\le T).
\end{equation}
The constants may depend on $M,\delta,g$ and the profile construction
but are uniform in $b\in[0,1]$, $\varepsilon$ and the path.

For smooth compactly supported $g\in H$, take instead initial data
$V_b(\varepsilon)+g$. Assuming just the global subtracted energy
inequality from zero, the same conclusion holds. In this case
$\|u(t-\varepsilon)-V_b(t)-g\|_2\le C t^{d/2}$ globally.
\end{proposition}

\begin{proof}
Write $u,Z$ at time $t-\varepsilon$ throughout, so the new
time starts at $\varepsilon$. In the first case put $V=V_b$,
$D'=D_b$. In the global case put $V=V_b+g$ and add
$-\nabla g+V_b\otimes g+g\otimes V_b+g\otimes g$ to $D_b$ to
obtain $D'$. This addition is bounded in spatial $L^2$.
In either case, with distance to the center on the torus,
\[
 |V|\le C/(\sqrt t+|x|),\qquad
 \int_\varepsilon^t\|D'\|_2^2\le C(t+t^{1/2+4\lambda})=o(t^d).
\]
The field $w=u-Z-V$ has initial value $J_\varepsilon g$ or zero,
respectively, and satisfies
\[
 \partial_t w-\Delta w+\diver(w\otimes w+F)+\nabla p=0,\qquad
 p=\mathcal R(w\otimes w+F),
\]
where
\[
 F=D'+V\otimes(w+Z)+(w+Z)\otimes V
             +w\otimes Z+Z\otimes w+Z\otimes Z .
\]
For a smooth nonnegative cutoff $\chi$ the subtracted local inequality reads
\begin{equation}\label{eq:signed}
 \tfrac12\int\chi |w(t)|^2+\int_\varepsilon^t\!\int\chi|\nabla w|^2
 \le L_\chi(t),
\end{equation}
where
\begin{align*}
 L_\chi(t)&=\tfrac12\int\chi |w(\varepsilon)|^2\\
 &\quad+\int_\varepsilon^t\!\int\big[
   \tfrac12 |w|^2(\Delta\chi+w\cdot\nabla\chi)
   +F:\nabla(\chi w)+p\,w\cdot\nabla\chi\big].
\end{align*}
To subtract the smooth $V$ from \eqref{eq:subtracted},
test the equation of $u-Z$ against $\chi V$, use the equation
of $V$ against $\chi w$ and integrate by parts. In the transport
term the flux $w\otimes w$ contributes only the displayed cubic
term, by solenoidality, with the identity understood by expanding
the corresponding cubic for $u-Z$. The global case uses only
$\chi=1$. The terms are integrable since $w$ is bounded in the
energy class and hence in $L^{10/3}_{t,x}\cap L^{8/3}_t L^4_x$,
and $Z\in L^8_t L^4_x$. The pressure can be taken as above by
subtraction of the two pressures. A time-dependent constant has
zero contribution.

\medskip\noindent\textbf{Continuous quantity to control.}
Fix $\chi$ supported in $B_2$, equal to one on $B_1$, with
$0\le\chi\le1$, and write $\chi_r(x)=\chi(x/r)$. Choose $r_0<1/8$.
In the local case set
\[
 H(t)=\max_{\sqrt t\le r\le r_0} r^{-2d}L_{\chi_r}(t)
 \quad(t\le r_0^2).
\]
In the global case set $H(t)=t^{-d}L_1(t)$.
These are continuous for $t\ge\varepsilon>0$ by joint continuity
of the integrals and compactness of the radius intervals. It suffices
to have \eqref{eq:signed} on dense times and radii, by weak continuity
and lower semicontinuity. In the local case
$\int_{B_{2r}}|J_\varepsilon g|^2\le C_g(2r+\varepsilon)^3$
for $r\ge\sqrt\varepsilon$, by Jensen's inequality. Fix $K$ larger
than the supremum of the resulting normalized initial terms by at
least one, also in the global case where those terms vanish.

If the estimate $H<K$ fails arbitrarily early, take first contacts
$t_j\downarrow0$ with $H(t_j)=K$ and $H(q)\le K$ throughout
$[\varepsilon_j,t_j]$. Denote by $r_j$ a maximizing radius locally,
or put $r_j=\sqrt{t_j}$ globally. For either case we have
\begin{equation}\label{eq:mass-center}
 \sup_{\varepsilon_j\le s\le q}\int_{B_R}|w(s)|^2+
 \int_{\varepsilon_j}^q\!\int_{B_R}|\nabla w|^2
 \le C R^{2d}\qquad (R\ge\sqrt q,\ \varepsilon_j\le q\le t_j).
\end{equation}
Indeed apply \eqref{eq:signed} at each earlier time and the same
radius, using the given global bounds beyond $r_0$. In the global
case the left side over the full space is at most $3K q^d$.

The ball $B_{\sqrt q}$ and doubled annuli in \eqref{eq:mass-center}
give $\|V(q) w(q)\|_2^2\le C q^{d-1}$, since $d<1$.
Here and below the product inside a norm denotes the product of
lengths. Also
\[
 \int_{\varepsilon_j}^t\|V Z\|_2^2\le C t^{1-\delta},
 \qquad
 \int_{\varepsilon_j}^t\|Z\|_4^4\le C t^{(3-\delta)/2}.
\]
For $wZ$ the global $L^{8/3}_t L^4_x$ bound on $w$ only gives
$\int_{\varepsilon_j}^t\|wZ\|_2^2\le C t^{1/2-\delta/4}$.
This suffices to show $\|F\|_{L^2_{t,x}}\to0$ on the original
strips. Thus $r_j$ must tend to zero. Otherwise along a subsequence
all cutoff derivatives are bounded, and all time integrals in
$L_{\chi_{r_j}}$ tend to zero. For the cubic and pressure terms use
the uniform $L^{10/3}_{t,x}$ bound, the $L^{5/3}_{t,x}$ bound on
$\mathcal R(w\otimes w)$ and the $L^2$ bound on $\mathcal R(F)$
on the bounded support. This would contradict the choice of $K$.

\medskip\noindent\textbf{Rescaled fluxes.}
Write $r=r_j$, $\sigma_j=\varepsilon_j/r^2$, $S_j=t_j/r^2$.
Pass to limits $\sigma_j\to\sigma$, $S_j\to S$, where
$0\le\sigma\le S\le1$. On $I_j=[\sigma_j,S_j]$ and $r^{-1}D$
write
\begin{align*}
 z_j&=r^{1-2a}w(r^2s,ry),&
 h_j&=r^{1-2a}Z(r^2s,ry),\\
 V_j&=r V(r^2s,ry),&
 F_j&=r^{2-2a} F(r^2s,ry).
\end{align*}
Use the centered fundamental cube on expanding tori. The rescaled
equation has flux $F_j+r^{2a}z_j\otimes z_j$. The estimates
\eqref{eq:mass-center} persist, with $z_j,s$ in place of $w,q$.
After extraction along a phase of $\log(r^2)$ modulo $P$,
$V_j$ converges locally uniformly for $s>0$ to
\[
 U^\theta(s,y)=s^{-1/2}U(\theta+\log s,y/\sqrt s).
\]
Here the mode vanishes after rescaling by the uniform $H^2$ bound
on its profile. We have $|V_j|\le C/(\sqrt s+|y|)$.

The squared space-time $L^2$ norm of a rescaled flux is its original
squared norm times $r^{-2d}$. Consequently the terms from $D',V Z,Z^2$
tend to zero globally in this norm. The global energy of $h_j$
is $O(r^{2(1-\delta-d)})$, and
$\|r^{2a} h_j\|_{L^8_s L^4_y}=O(r^{(2-\delta)/4})$.
On each fixed ball $z_j$ is bounded in $L^{8/3}_s L^4_y$ by
\eqref{eq:mass-center}. Hence $r^{2a} z_j h_j\to0$ in
$L^2$ there, and globally in the global case by the full energy
bound (on a torus of side $L$ use
$\|f\|_6\le C(\|\nabla f\|_2+L^{-1}\|f\|_2)$ by scaling). The remaining terms in $F_j$ satisfy
\begin{equation}\label{eq:tail-center}
 \|V_j(s) z_j(s)\|_2^2\le C s^{d-1},\qquad
 \|\mathbf1_{|y|>R} V_j(s)z_j(s)\|_2^2\le C R^{2d-2}
 \quad(R\ge2).
\end{equation}

On each fixed ball $B_R$, $R\ge2$, the pressure is the sum of
a bounded $L^2_{s,y}$ term and a term tending to zero in
$L^{5/3}_{s,y}$. Indeed the double Riesz transforms are uniformly
bounded on both spaces by scaling. For $r^{2a}z_j\otimes z_j$
and the two mixed products with $h_j$, first restrict to $B_{2R}$
and use the local $L^{10/3}_{s,y}$ and mixed-norm estimates.
The contribution from the complement on $B_R$ is bounded by
\[
 C r^{2a}\sum_{k\ge1}
 \big[(2^kR)^{2d-3}+(2^kR)^{d-3}\sup_{s\in I_j}\|h_j(s)\|_2\big].
\]
This follows from the mass bounds and the kernel estimate by
inverse cubed distance. On a torus the latter follows by subtracting
the Euclidean fundamental solution with a cutoff from the periodic
Green function on the unit torus and then scaling. The regular
remainder has bounded second derivatives on the unit torus.

\medskip\noindent\textbf{Identification of the limit.}
The equation bounds the derivatives of all compact smooth test
pairings in $L^{5/3}(I_j)$, including nonsolenoidal tests.
After constant extension of the pairings at the endpoints we may
extract uniform convergence on $[0,1]$ for a countable dense family.
The resulting weakly continuous local $L^2$ limit $z$ on $[\sigma,S]$
has zero initial trace, since
\[
 \|z_j(\sigma_j)\|_{L^2(B_R)}
 \le C_R r^{3/2-d}
\]
for fixed $R\ge1$. Extending the fields by zero in time outside
$I_j$ yields strong local space-time $L^2$ convergence to the
zero-extended limit. Indeed compactness of the $H^1$ unit ball in
$L^2$ on each ball permits approximation in spatial $L^2$ by
projections onto finitely many smooth compact tests, with arbitrarily
small error times the $H^1$ norm. Integrate this error using
\eqref{eq:mass-center} and use convergence of the projected
coefficients on the moving intervals. This includes $\sigma=S$.

For $\sigma<S$ the limit solves the linearized equation about
$U^\theta$ on solenoidal tests. Its growth bound is
$\|z(s)\|_{L^2(B_R)}\le C R^d$ for $R\ge\sqrt s$, by first taking
slightly larger radii. In particular its linear flux
$J=U^\theta\otimes z+z\otimes U^\theta$ is in global space-time
$L^2$, with squared spatial norm at most $C s^{d-1}$. We recall
the recovery argument of \cite{Goel} to exclude harmonic terms.
The field
\[
 v(s)=-\int_\sigma^s e^{(s-q)\Delta}\PP\diver J(q)\,dq
\]
is continuous in global $L^2$, with $\|v(s)\|_2^2\le C s^d$ by
the heat energy inequality. The curl of $z-v$ solves the heat
equation with zero initial data. The growth estimate gives a
uniform tempered distribution bound and continuity on Schwartz
tests by approximation. Testing against backwards heat evolutions
of Schwartz functions gives zero curl. Thus $z-v$ is harmonic
and the mean value bound $C R^{-3/2}(1+R^d)$ gives $z=v$.

If $\sigma>0$ uniqueness of the linear evolution yields $z=0$.
Otherwise $\|s^{1/2}z(s,\sqrt s\,\cdot)\|_2\le C s^a$.
Apply Proposition~\ref{prop:profile} from $q$ to $s$ with any
$\lambda<a'<a$. The same norm at $s$ is at most
$C(s/q)^{a'}q^a$, which tends to zero as $q\downarrow0$.

\medskip\noindent\textbf{Contradiction at contact.}
By \eqref{eq:tail-center} and strong local convergence,
$V_j z_j\to0$ in global space-time $L^2$, by first excluding a
short interval near zero and the exterior of a large ball.
Thus $F_j\to0$ in local $L^2$ and globally in the global case.
In the local case the pressure estimates now give convergence to
zero in $L^{5/3}$ on fixed balls, and $z_j\to0$ locally in $L^3$
by interpolation. After rescaling, $r^{-2d}L_{\chi_r}(t_j)$
has exactly the form in \eqref{eq:signed} on $I_j$ with cutoff
$\chi$, flux $F_j$, and cubic term multiplied by $r^{2a}$.
Every term tends to zero, including the flux paired with the
bounded local $L^2$ gradient. In the global case there is only
the flux paired with the globally bounded gradient. Either
conclusion contradicts contact at $K$.

We obtain \eqref{eq:center-out} from \eqref{eq:mass-center}
and the bound on $Z$ since $1-\delta>d$. In the global case
the $L^2$ norm of $g$ on $B_{R\sqrt t}$ is $O_R(t^{3/4})$,
which also suffices.
\end{proof}

\section{An extension to stopped energy inequalities}\label{sec:stopped}

For the dense set construction we can dispense with both suitability
and a pathwise energy inequality. We use only the weak equation,
weakly continuous paths in $H$ locally in $L^2_tH^1_x$, and
\begin{equation}\label{eq:stopEnergy}
 \E\left[\|u(\tau)\|_2^2+2\int_0^\tau\|\nabla u\|_2^2\,ds\right]
 \le\|u(0)\|_2^2+\E\int_0^\tau\|G(u)\|_{\rm HS}^2\,ds
\end{equation}
at every bounded stopping time, with finite right side.
It suffices that the noise term in the weak equation be a continuous
$H$-valued martingale with covariance density $G(u)G(u)^*$.

This covers the almost sure supermartingale formulation of
\cite[Definitions 3.2--3.3, in particular MP3]{FRstop}.
Indeed discretize a bounded stop upwards on finite grids containing
zero with all other grid times outside the exceptional null set.
Discrete optional sampling gives \eqref{eq:stopEnergy} on the grids.
Weak lower semicontinuity, Fatou and integrability of the covariance
integral on a fixed larger interval give the assertion. For the
additive martingale problem, the scalar martingales in MP2 assemble
into a continuous $H$-valued martingale by polarization and Doob's
inequality on the tails of an orthonormal expansion, since the
covariance is trace class. The $L^\infty_t H$ bound and continuity
of the test pairings give weak continuity in $H$.

\begin{proposition}\label{prop:stopped}
Let $g\in H$ be smooth and compactly supported and start at
$V_b(\varepsilon)+g$. Under \eqref{eq:stopEnergy},
\[
 \Prob\big(\|u(t-\varepsilon)-V_b(t)-g\|_2> t^{d/2}\big)
 \le C(t^{1-d}+t^{1/2+4\lambda-d})
\]
uniformly in $b\in[0,1]$ and $0<\varepsilon\le t$ sufficiently small.
\end{proposition}

\begin{proof}
Use shifted time $q$ and $V=V_b+g$, $D'$ as in the global case of
Proposition~\ref{prop:center}. This time put
$w(q)=u(q-\varepsilon)-V(q)$ without subtracting any noise.
Write $M(q)$ for the driving martingale from $\varepsilon$, and
$Q(q)=\|G(u(q-\varepsilon))\|_{\rm HS}^2$.
By \eqref{eq:stopEnergy} at deterministic times and Gronwall,
$\sup_{\varepsilon\le q\le1}\E Q(q)\le C$ uniformly.
For intervals $I\subset[\varepsilon,t]$ write
\[
 A(I)=\int_I q^{-d}(\|\nabla w\|_2^2+q^{-1}\|w\|_2^2)\,dq,\qquad
 B(I)=\int_I q^{-d}\|Vw\|_2^2\,dq .
\]
Stop at the first time $A([\varepsilon,q])=1$, or at $t$ if earlier,
and denote this stop by $\tau$ and $I_*=[\varepsilon,\tau]$.
The integrated quantity is continuous and adapted.

\medskip\noindent\textbf{Weighted energy.}
For every stop $\rho\in[\varepsilon,t]$, testing the weak equation
against the smooth deterministic $V$ and using its residual gives
\[
 \E\left[\|w(\rho)\|_2^2+
 2\int_\varepsilon^\rho\|\nabla w\|_2^2\,dq\right]
 \le \E\int_\varepsilon^\rho
 \left[Q+2\int(V\otimes w+D'):\nabla w\right]dq .
\]
Indeed $w(\varepsilon)=0$, transport by the solenoidal fields
cancels in the expansion, and the martingale tested against $V$
has mean zero at $\rho$. Use $\rho=s\wedge\tau$ and integrate
these inequalities against $d\,s^{-d-1}ds$ on $[\varepsilon,t]$
plus an atom of mass $t^{-d}$ at $t$. Each time integral acquires
the weight $q^{-d}$, and the terminal term gives both the weighted
stopped norm and $d\int_{I_*}q^{-d-1}\|w\|_2^2\,dq$. Young's
inequality now yields
\begin{equation}\label{eq:stopWeighted}
 \E[\tau^{-d}\|w(\tau)\|_2^2+d A(I_*)]
 \le 2\E B(I_*)+C(t^{1-d}+t^{1/2+4\lambda-d}).
\end{equation}
Here $\int_\varepsilon^t q^{-d}\|D'\|_2^2\,dq$ has the indicated
bound by summation on geometric intervals.

\medskip\noindent\textbf{Control on a finite interval of logarithmic time.}
For an integer $N\ge3$ and $\varepsilon\le T\le t$ take
$I=I_*\cap[Te^{-N},T]$, $J=I_*\cap[T/e,T]$ and put
\[
 L_T=T^{-d}\left(\int_\varepsilon^T\|D'\|_2^2\,dq+
                 \sup_{\varepsilon\le q\le T}\|M(q)\|_2^2\right).
\]
For all sufficiently large fixed $N$ we claim, for some $C_N,T_N>0$,
\begin{equation}\label{eq:longBlock}
 B(J)\le \frac{d}{4N} A(I)+C_N L_T\qquad(0<T<T_N).
\end{equation}
This estimate is deterministic on paths satisfying the weak equation.
It uses only $A(I)\le1$ and the prescribed initial value if the
interval starts at $\varepsilon$.

Suppose for fixed $N$ the claim fails, so there are $T_j\downarrow0$
violating it with $C_N=j$. As $B(J)\le C A(I)$,
$m_j=A(I)^{1/2}\in(0,1]$ and $L_{T_j}/m_j^2\to0$.
Write $r=\sqrt{T_j}$ and on $I/T_j=[l_j,h_j]\subset[e^{-N},1]$ set
\[
 z_j(s,y)=r^{1-2a} w(r^2s,ry)/m_j,\qquad V_j=r V(r^2s,ry).
\]
Thus $h_j\ge e^{-1}$, and
\[
 \int_{l_j}^{h_j}s^{-d}(\|\nabla z_j\|_2^2+
                   s^{-1}\|z_j\|_2^2)\,ds=1.
\]
On solenoidal tests the drift is the linearization about $V_j$
plus the negative divergence of the two fluxes
$r^{2a}m_j z_j\otimes z_j$ and $r^{2-2a}D'(r^2s,ry)/m_j$.
Their space-time $L^1$ and $L^2$ norms respectively tend to zero.
The transformed additive path $r^{1-2a}M(r^2s,ry)/m_j$ tends to
zero in supremum $L^2$ norm by the same normalization.
Pass to converging endpoints $l,h$ and a background phase as before.

We give details of compactness here because there is no bound on
the supremum in time of $\|z_j\|_2$. For each compact smooth
solenoidal test (automatically of integral zero by testing divergence
against coordinate functions), increments of the pairings are bounded by
$C_{N,\mathrm{test}}|s-s'|^{1/2}+o(1)$ by the equation and the
last estimates. The pairings are uniformly bounded by averaging
if $l_j=e^{-N}$, since $h_j\ge e^{-1}$. Otherwise the initial
pairing is zero. Thus even on shrinking intervals a countable
dense set of these pairings has uniformly converging subsequences
after constant extension. After extension by zero for the fields,
take a weak $L^2_s H^1_y$ limit locally, with the same global
integral bound by exhaustion. The convergence is strong in
$L^2_s L^2(B_R)$ for each fixed $R$. To see this, for every
$\eta>0$ one has on the expanding domains
\[
 \|f\|_{L^2(B_R)}\le\eta\|f\|_{H^1}
   +C_{\eta,R}\max_{i\le k}|\langle f,\varphi_i\rangle|
\]
for solenoidal $f$ and finitely many compact smooth solenoidal
tests on $\R^3$, once the domains are sufficiently large.
Otherwise normalize the global $H^1$ norm to one and exhaust a
countable dense test family. Local Rellich compactness gives
a nonzero global $L^2$ solenoidal limit orthogonal to every
solenoidal test, an impossibility. For two different domains the
same argument bounds the local difference by $\eta$ times the
\emph{sum} of the two global norms and the test differences.
Integrate this estimate and use the $L^2$ convergence in time of
the zero-extended scalar pairings. This proves strong convergence
also for $l=h$, in which case the limit is zero.

For $l<h$ the limit $z$ solves the linearized equation about
$U^\theta$ in the global energy class on $[l,h]$.
Indeed the weak equation extends by density to solenoidal
$H^1$ tests, and the time derivative in the dual is in $L^2$
since $l>0$. This gives a continuous $L^2$ representative.
If $l>e^{-N}$ its initial trace is zero by the pairing convergence,
so $z=0$. If $l=e^{-N}$, averaging gives $s_0\in[e^{-N},e^{1-N}]$
with $s_0^{-d}\|z(s_0)\|_2^2\le1$. By
Proposition~\ref{prop:profile}, for fixed $\lambda<a'<a$,
\[
 s^{-d/2}\|z(s)\|_2
 \le C_{a'}(s_0/s)^{a-a'}\qquad(e^{-1}\le s\le h).
\]
The constant is independent of $N$. The potential integral
$B(J)/m_j^2$ converges to
$\int_{e^{-1}}^h s^{-d}\|U^\theta z\|_2^2\,ds$ with the limit
extended by zero. This follows by local strong convergence and
the uniform $O(R^{-2})$ tail from $|V_j|\le C/|y|$.
Hence its limit is at most $C e^{-2(a-a')(N-2)}$, strictly below
$d/(4N)$ for all sufficiently large $N$. This contradiction
proves \eqref{eq:longBlock}.

\medskip\noindent\textbf{Summation.}
Use $T=t e^{-k}$, $k=0,1,\ldots$, down to $T\ge\varepsilon$.
The short intervals partition $I_*$ up to endpoints and the long
ones overlap at most $N$ times almost everywhere. Doob's inequality
gives $\E L_T\le C(T^{1-d}+T^{1/2+4\lambda-d})$. Summing
\eqref{eq:longBlock} and absorbing $(d/2)\E A(I_*)$ in
\eqref{eq:stopWeighted} bounds both $\E A(I_*)$ and the expected
weighted terminal norm squared by $C_N(t^{1-d}+t^{1/2+4\lambda-d})$.
On $\{\tau<t\}$ the integral equals one, and on $\{\tau=t\}$
we control the desired norm. This proves the proposition.
\end{proof}

\section{Incompatible limits and singular laws}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $s$ as in the theorem. Choose $\lambda<a<2\lambda$, $d=1/2+2a$ as in Proposition~\ref{prop:center}, so $d/2=1/4+a<1/2$. Fix $\psi$ and the family of Proposition~\ref{prop:cut}. First use a center at zero. Suppose $h=g+\psi$ where $g\in H^s_\sigma$ satisfies the centered condition of Proposition~\ref{prop:center}. For $0<\varepsilon\to0$ set
\[
 h_{b,\varepsilon}=V_b(\varepsilon)+J_\varepsilon g.
\]
These smooth data tend to $h$ in $H^s_\sigma$ by Proposition~\ref{prop:cut} and the approximate identity property. They have uniformly bounded energy. For every $\eta>0$ there are $T,C>0$ independent of $b,\varepsilon$ and of the chosen suitable law such that, with probability at least $1-\eta$,
\begin{equation}\label{eq:event}
 \|u(q)-V_b(q+\varepsilon)\|_{L^2(B_{R_*\sqrt{q+\varepsilon}})}
       \le C(q+\varepsilon)^{1/4+a}\quad(0<q\le T,\ 0<\varepsilon\le T).
\end{equation}
Here each solution has its own fixed $\varepsilon$, and the estimate is simultaneous in $q$. This follows by taking $M$ large in Lemma~\ref{lem:noise} and then $2T$ small in Proposition~\ref{prop:center}. Take $R_*\ge1$ as in Proposition~\ref{prop:profile} and shrink $T$ so that every observation ball $B_{R_*\sqrt{q+\varepsilon}}$ lies inside the unmodified core $B_{\rho/4}$ (and hence within a single Euclidean coordinate chart on $\T^3$).

For $q$ small define the affine scalar observation
\[
 L_q(v)=\frac{\langle v-u_*(q), X(q)\rangle_{L^2(B_{R_*\sqrt q})}}
                   {\|X(q)\|_{L^2(B_{R_*\sqrt q})}^2}.
\]
By Proposition~\ref{prop:profile}, combining the physical prefactor $q^{\lambda-1/2}$ with the spatial scaling factor $q^{3/4}$ from the volume of $B_{R_*\sqrt q}$ yields $\|X(q)\|_{L^2(B_{R_*\sqrt q})}\ge c q^{1/4+\lambda}$, so the denominator is at least $c^2 q^{1/2+2\lambda}$. In particular $L_q$ is continuous even for the weak topology of $H$ and $L_q(V_b(q))=b$. For each fixed such $q$, on \eqref{eq:event},
\[
 |L_q(u(q))-b|\le C c^{-1}(q+\varepsilon)^{1/4+a}
                        q^{-1/4-\lambda}+o_{\varepsilon\to0}(1)
\]
by smoothness at positive times. Take $\eta=1/4$, $b=0,1$. For all sufficiently small fixed $q$ the bound is below $1/4$ for all sufficiently small $\varepsilon$. Composing $L_q$ with a continuous function valued in $[0,1]$, zero below $1/4$ and one above $3/4$, proves~(ii). For smooth compactly supported $g$ use $V_b(\varepsilon)+g$ instead. Proposition~\ref{prop:stopped} bounds the failure probability at $q+\varepsilon$ by a quantity tending to zero with $q+\varepsilon$. The extra $g$ on the observation ball costs $O_g(q^{3/4})$ in norm. This proves the stopped-energy discontinuity assertion at these data, which are dense in $H^s_\sigma$ by smooth approximation and the smallness of $\psi$ in Proposition~\ref{prop:cut}.

For~(i), fix $b$ and pass by Proposition~\ref{prop:laws} to a limiting global suitable law from $h$. For any finite list of positive dyadic times $q\le T$, the closed inequalities
\[
 |L_q(u(q))-b|\le C c^{-1} q^{a-\lambda}
\]
hold jointly with probability at least $1-\eta$ in the limit. Indeed use the preceding bounds with an arbitrarily small enlargement and convergence of the scalar observations. Pass to the whole countable list. As $\eta$ was arbitrary, $L_{2^{-j}}(u(2^{-j}))\to b$ almost surely. Distinct $b$ thus give mutually singular restrictions, with no joint choice of the limiting processes required.

Finally allow any center $x$ in a fixed compact cube of positive volume in $D$, translating the profiles and observations. All arguments remain valid since the coefficient after translation is still globally Lipschitz with the same bounds. Let $\mathcal C_k$ consist of velocities $h\in H^s_\sigma$ for which some such $x$ satisfies
\[
 \int_{B_r(x)}|h-\psi(\cdot-x)|^2\le k r^3 \quad(0<r<1).
\]
This is closed by compactness of the cube and continuity of translation. For each $g\in H^s_\sigma$, almost every $x$ gives $g+\psi(\cdot-x)\in\bigcup_k\mathcal C_k$ by differentiation of $|g|^2$. The law of $\psi(\cdot-x)$ for uniform $x$ is compactly supported in $H^s_\sigma$ and witnesses prevalence of this union. The union is independent of the diffusion.
\end{proof}

\subsection*{Comparison at the Sobolev threshold}
On the mean-zero torus, \cite[Definition 2.2]{Romito} uses energy after subtracting the stochastic heat convolution for additive noise. Its inequality from zero is precisely the global version of \eqref{eq:subtracted}: the advector is $u=v+Z$ and the work term is $\int Z\cdot(u\cdot\nabla)v$ by solenoidality. The exceptional set of starts excludes zero. Intersect the inequalities from zero at rational endpoints and extend to every endpoint by weak lower semicontinuity and continuity of the work integral. The convolution bounds of Lemma~\ref{lem:noise} then follow for $Z$ alone by the constant coefficient, independently of the velocity. In the global case of Proposition~\ref{prop:center} no uniform a priori velocity bound is needed: the contact radius is $\sqrt{t_j}$ and the global mass and gradient bounds in \eqref{eq:mass-center} follow from $L_1$ alone. Thus the dense discontinuity conclusion holds for that definition as well. In particular for the covariances of \cite[Assumption 2.4]{Romito}, the positive strong Feller result above $1/2$ cannot extend even as ordinary Feller continuity below $1/2$.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}